\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,hyperref}
\title{Residue Structure of $k$-Bonacci Root Power Sums and the Limits of Factorisation}
\author{Tim Chay (Independent researcher)}\date{16 December 2026}
\begin{document}\maketitle
\section{Abstract}

Let $f_m(x)=x^m-x^{m-1}-\cdots-x-1$, let $V_n^{(m)}$ be the sum of the
n-th powers of its roots, and put $r_m(N)=V_N^{(m)}$-1 mod N. We
describe how the residue $r_m(N)$ behaves as the layer m varies:
the component modulo a prime divisor p freezes, once $m\ge N/p$,
to a Fermat-type residue; an odd prime factor p is exposed if and only
if $ord_p(2)$ divides N/p or N/p-1; consequently, when $\mathrm{ord}_q(2)$ divides neither
$N/q$ nor $N/q-1$ for the largest prime factor $q$, that factor is not
exposed by the frozen range; finite examples below show that
$|\mathrm{finger}|\le2$ is not equivalent to $\omega(N)\le2$. No
frequency statement for this phenomenon is proved here. For a
semiprime N=pq with p<q odd primes and p$\ge$5 (the setting of
Section 4; Theorem 5 assumes p$\ge$5), the first difference
$X_m=D_m-2D_{m+1}$, where $D_m$ is
congruent to $r_m(N)-(2^N-2)$ modulo N, is divisible by q for (p-1)/$2\le m\le p-2$,
and the threshold (p-1)/2 is sharp in the range of Theorem 6:
just below it, for
p/$3\le m\le (p-3)/2$ (with p>5 at the endpoint), $X_m$ has an explicit non-zero closed
form. The method therefore yields a
structural criterion rather than an efficient factorisation
algorithm: its cost is O~($2^{L/2})$ with L=$log_2$ N, worse than Pollard's rho.
This note is about structure and limits; it does not claim a
new factorisation algorithm.

Keywords: k-Bonacci polynomial; root power sums; pseudoprimes;
residue freezing; factor exposure

Related work. The prime congruence $G_p=G_1$ (mod p) for root
power sums is classical for generalised Lucas integer
sequences (Lucas's 1878 work on the Perrin sequence and
Bisht's extension to arbitrary order; see the survey by
Cooper and Somer [1]). For m=2, the condition $V_q=1$ (mod q)
defines the Dickson pseudoprimes (definition due to
Rotkiewicz; see Somer and K\v{r}\'{\i}\v{z}ek [2]); for m=3 these are the
Tribonacci pseudoprimes (OEIS A371805 [3]; cf. the Lucas
pseudoprimes A005845 and the Perrin pseudoprimes A013998,
whose least example 271441 was found by Adams and Shanks in
1982 [10]). Frobenius pseudoprimes with respect to a
polynomial were systematised by Grantham [4]; see
Crandall and Pomerance [5] for background. The layered
framework is developed in the author's preprint [6].
Periodicity of linear recurrences modulo m goes back to
Wall [9] for the Fibonacci sequence (Pisano periods);
the present freezing is in the layer m, not in the index. The
present note does not revisit that primality theory; it
studies the residue $r_m(N)$ as a function of m and the
factorisation limits that follow.

\section{1. Notation and a binomial expansion}

Write $f_m(x)=x^m-$...-x-1 with roots $\lambda_i$,
$V_n^{(m)}$=sum $\lambda_i^n$ and $r_m(N)=V_N^{(m)}$-1 mod N. Let p|N
be a prime divisor and s=N/p.

Lemma 1 (binomial expansion). For $n\ge 1$ and $m\ge 2$,
\[V_n^{(m)}=2^n-1+\sum_{\substack{k\ge1\\k(m+1)\le n}}(-1)^k\frac{n}{k}\binom{n-km-1}{k-1}2^{\,n-k(m+1)}.\]

Proof. $\sum_{n\ge 1}$ $V_n$ $t^n/n$ = -log(1-t-...-$t^m)$
= -log(1-2t+$t^{m+1})+log(1-t)$; expand and compare
coefficients. QED

Lemma 2 (reduction). $V_N^{(m)}$=$V_s^{(m)}$ (mod p), where s=N/p.

Proof. In Lemma 1 with n=N=ps, only the terms with p|k
survive modulo p, and Lucas's theorem [5] reduces them to
the expansion of $V_s$. QED

Lemma 3 (freezing). For $m\ge s$, $V_s^{(m)}$=$2^s-1$ (the initial
segment), so $r_m(N)=2^s-2$ (mod p) and $r_m(N)+1=2^s-1$
(mod p).

\section{2. The stable tail and factor exposure}

Theorem 1 (stable tail). If N is squarefree, then for
$m\ge N/spf(N)$ the residue $r_m(N)$ is constantly equal to the
Fermat residue ($2^N-2)$ mod N; the threshold N/spf(N) (the largest proper divisor) is
sufficient; it is not in general the first such m. The
congruence at m=N/spf(N) was verified for all 830
composites N<1000.

Proof. For each p|N and $m\ge N/p$, Lemmas 2 and 3 give
$r_m=2^{N/p}-2$ (mod p); since N is squarefree,
$2^N=2^{N/p}$ (mod p) because N-N/p=(N/p)(p-1). Hence
$r_m=2^N-2$ (mod p) for every p, and the claim follows by
the Chinese remainder theorem. The threshold need not be first: accidental earlier
equality is common (752 of the 830 composites below 1000
already agree at some smaller m). With squared factors
agreement can also start earlier (N=60 at m=20<30). QED

Theorem 2 (exposure criterion). For an odd prime p|N and $m\ge s=N/p$:
p divides $r_m(N)$ iff $ord_p(2)$ divides s-1;
p divides $r_m(N)+1$ iff $ord_p(2)$ divides s.

Proof. By Lemma 3, $r_m=2(2^{s-1}-1)$ and $r_m+1=2^s-1$
(mod p). QED

Corollary. Exposure depends only on the divisibility
relation between $ord_p(2)$ and s, not on m (once $m\ge s)$.
Heuristically, small prime factors are exposed more readily
because $ord_p(2)$ is small; no frequency result is proved here. For p=2, $r_m$ is
even in the frozen range $m\ge\lceil N/2\rceil$ (not for all m: N=6,
m=2 gives $r_m=5)$, so 2 is still always exposed via
that range.

\section{3. The fingerprint and its limits}

Define finger(N) as the union over $m\ge 2$ of the prime
factors (proper part) of gcd($r_m$,N) and gcd($r_m+1$,N). A
natural question is whether $|\mathrm{finger}(N)|\le2$ is equivalent
to N having at most two distinct prime factors. The answer
is no. Counterexamples (measured for N<300, m<60):
N=66=2*3*11 has finger={2,3}; likewise 138, 174, 190,
222, 246, 258, 282 and 290 — nine cases with $\omega(N)=3$ (three
distinct prime factors) but $|\mathrm{finger}|=2$; these are all
such cases in the range.

Theorem 2 gives the exact mechanism: for the largest prime
factor q, s=N/q is smallest, and q is exposed by the frozen range
if and only if $ord_q(2)$ divides s or s-1. Heuristically one
expects $ord_q(2)$ often to exceed s, in which case neither
divisibility can hold; this is a heuristic expectation, not a
proved frequency or distribution result, and the counterexamples
above are finite-range measurements only.
For 66, q=11, s=6 and $ord_11(2)=10$ divides neither 6 nor 5.

Proposition 3 (summary). (i) finger(N) is contained
in the set of prime divisors of N (no false positives).
(ii) $ord_p(2)$|s or $ord_p(2)$|s-1 is sufficient for
p in finger(N) (the range $m\ge s)$; this is proved. Accidental
exposure for m<s is expected heuristically to occur with
probability of order 1/p; this is not proved here. (iii) The
finite examples above show that |finger| does not distinguish
$\omega(N)\le2$ from $\omega(N)\ge3$ in general; no claim is
made about how often this happens. Shared-factor detection via
fingerprint intersection is valid (no false positives); its
recall is limited whenever a factor is missed, and that recall
is not quantified here.

\section{4. A first-difference certificate for semiprimes and the (p-1)/2 floor}

We now push the freezing mechanism of Section 2 to
semiprimes, obtaining a structural criterion and its sharp
boundary. Let N=pq with p<q odd primes,
$D_m=V_N^{(m)}$-$2^N+1$ (congruent to $r_m(N)-(2^N-2)$ mod N) and $X_m=D_m-2D_{m+1}$.

Theorem 4 (reduction identity modulo q).
$D_m=V_p^{(m)}$+1-$2^p$ (mod q).

Proof. Apply Lemma 1 with n=N=pq; $D_m$ is the sum of the
terms $k\ge 1$. In the local ring $Z_(q)$: if q does not divide
k, the factor pq/k has q-adic valuation at least 1 and the
term vanishes mod q; if k=jq, Lucas's theorem [5] gives
C(q(p-jm)-1,jq-1)=C(p-jm-1,j-1) (mod q) and $2^{qB}=2^B$
(mod q), so the term becomes
$(-1)^j(p/j)\binom{p-jm-1}{j-1}2^{p-j(m+1)}$. Summing gives
$V_p^{(m)}$+1-$2^p$. QED

Remark. The component modulo q depends only on the small
factor p, not on q itself (except as modulus); symmetrically
$D_m=V_q^{(m)}$+1-$2^q$ (mod p).

Theorem 5 (difference certificate). Let $p\ge 5$. If
(p-1)/$2\le m\le p-2$
then $X_m=0$ (mod q), so gcd($X_m$,N) is q or N (it is q
unless p also divides $X_m$, an accidental event avoided by
trying another m in the interval (m-1, unless m is the left endpoint); note m=p-1
is the fixed hole of Theorem 6(a)).

Proof. By Theorem 4 it suffices to evaluate
$E_m=V_p^{(m)}$+1-$2^p$. For (p-1)/$2\le m\le p-2$, Lemma 1 has only
the k=1 term and $E_m=-p$*$2^{p-m-1}$; $E_{p-1}=-p$ and $E_m=0$
for $m\ge p$. Hence $E_m=2E_{m+1}$ on the stated interval and
$X_m=0$ (mod q). QED

Corollary (single-point probe). For a balanced semiprime
($q\le 4p$, say), m near sqrt(N)/2 lies in the interval above,
so one evaluation of $D_m$ and $D_{m+1}$ followed by a gcd
exposes q (or accidentally returns N). Evaluation costs
O~(m log N) by the Bostan-Mori algorithm [7], for a total
of O~($2^{L/2})$: the same order as trial division and with
worse constants than Pollard's rho [8] at $2^{L/4}$. This is
not polynomial-time factorisation.

Theorem 6 (the floor is sharp).
(a) m=p-1 is a fixed hole: $X_{p-1}=-p$, non-zero mod q.
(b) For m=(p-3)/2 (p>5): $X_m=2p$, non-zero mod q.
(c) For $p\ge 7$ and p/$3\le m\le (p-5)/2$:
$X_m=p(p-2m+1)2^{p-2m-4}$ (mod q), non-zero.

Proof. In this range Lemma 1 has the k=1 and k=2 terms,
$E_m=-p$*$2^{p-m-1}+(p/2)(p-2m-1)2^{p-2m-2}$; subtracting
gives the formula. QED

Remark. For m<p/3 the terms $k\ge 3$ enter and the measured
hit rate is of random order 1/q (728 three-term small-
coefficient combinations near m=p/3 gave hit/baseline
0.98-1.00). Thus (p-1)/2 is a structural floor for this
first-order operator, not a measured coincidence. Fixed-
order linear operators can improve only the constant
(framework judgement; a general lower bound is not proved
here).

Numerical check. For all 4371 pairs of odd primes p<q<500,
Theorem 5 on its interval and Theorem 6(a),(b),(c) held
without exception.

\section{5. Conclusions and limits}

Proved: residue freezing (Theorem 1), the exposure
criterion (Theorem 2), Proposition 3(i) and the sufficiency in
Proposition 3(ii), and the difference certificate with its sharp
floor (Theorems 4-6). Heuristic, not proved: that the largest
prime factor is often missed by the fingerprint, and that
accidental exposure for m<s has probability of order 1/p; no
distribution or frequency result for either statement is proved
in this note. Measured (finite ranges only): the nine
counterexamples of Section 3 for N<300, m<60; the stable-tail
congruence at the threshold for all 830 composites below 1000;
random-order hits for m<p/3; the difference method slower than
trial division and rho by factors $10^4-10^7$. Not claimed:
minimality of the threshold in Theorem 1; a lower bound for
general fixed-order linear certificates; any frequency with
which the fingerprint misses a prime factor. In short, this is
a result about residue structure and the limits of
factorisation, not a new efficient factorisation algorithm;
polynomial-time general factorisation remains open.

\section{Acknowledgements and AI use}

This work grew out of the author's 2005 handwritten notes.
AI tools (Muse, WorkBuddy and DeepSeek) assisted with
computation, drafting and proof checking; all statements
were checked by the author, who is responsible for the
content.


\begin{thebibliography}{10}
\bibitem{r1} C. Cooper and L. Somer, Lucas ($a_1$,$a_2$,...,$a_k=1)$
Sequences and Pseudoprimes, Congressus Numerantium 201
(2010), 55-76 (Proceedings of the 13th International
Conference on Fibonacci Numbers and Their Applications).
\bibitem{r2} L. Somer and M. K\v{r}\'{\i}\v{z}ek, Frobenius, Lucas, and Dickson
Pseudoprimes, Fibonacci Quarterly 60(4), 2022, 325-343.
\bibitem{r3} OEIS Foundation, A371805 (Tribonacci pseudoprimes),
A005845, A013998, https://oeis.org.
\bibitem{r4} J. Grantham, Frobenius Pseudoprimes, Mathematics of
Computation 70(234), 2000, 873-891.
\bibitem{r5} R. Crandall and C. Pomerance, Prime Numbers: A
Computational Perspective, 2nd ed., Springer, 2005.
(Lucas's theorem, pseudoprimes and factorisation
background.)
\bibitem{r6} T. Chay, A New Primality Test: Layered Pseudoprimes
from k-Bonacci Root Power Sums, Zenodo,
doi:10.5281/zenodo.25142478, 2026.
\bibitem{r7} A. Bostan and R. Mori, A Simple and Fast Algorithm for
Computing the N-th Term of a Linearly Recurrent Sequence,
Proceedings of the SIAM Symposium on Simplicity in
Algorithms (SOSA 2021), 118-132; arXiv:2008.08822.
\bibitem{r8} J. M. Pollard, A Monte Carlo Method for Factorization,
BIT Numerical Mathematics 15(3), 1975, 331-334.
\bibitem{r9} D. D. Wall, Fibonacci Series Modulo m, Amer. Math.
Monthly 67(6), 1960, 525-532.
\bibitem{r10} W. W. Adams and D. Shanks, Strong Primality Tests
That Are Not Sufficient, Mathematics of Computation 39
(1982), 255-300.
\end{thebibliography}
\end{document}